\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The eight-vertex flexible polyhedron of Gallet, Grasegger, Legersky and Schicho answers a question of Alexandrov and Volokitin},pdfauthor={Kish.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Pent}{\mathrm{B}_5}
\newcommand{\Sub}{\mathrm{S}}
\newcommand{\T}{\mathrm{T}}
\newcommand{\B}{\mathrm{B}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\codeurl}{\url{https://github.com/kishworlds/flexpoly-diagonals}}

\title[All diagonals change in the eight-vertex flexible polyhedron]{The eight-vertex flexible polyhedron of Gallet, Grasegger, Legersk\'y and Schicho answers a question of Alexandrov and Volokitin}
\author{Kish.}
\address{Independent. ORCID: \href{https://orcid.org/0009-0000-6582-2054}{0009-0000-6582-2054}}
\date{December 5, 2026}

\begin{document}

\begin{abstract}
Alexandrov and Volokitin (2024) asked whether there is a flexible polyhedron in $\R^3$, without boundary
and without self-intersections, all of whose diagonals change length during the flex (their Problem~3).
We observe that the answer is yes, and that an example already exists: the flexible embedded polyhedron
with $8$ vertices constructed by Gallet, Grasegger, Legersk\'y and Schicho (2024). It has $10$ diagonals,
and we show by an exact computation in rational arithmetic that each of them changes length along its flex.
The polyhedron, its flex and the proof that it is embedded are theirs; our contribution is only the
connection with Problem~3 and the verification. Because the dihedral angles at its vertex of degree~$3$ stay constant, it does not answer
Problems~1 and~2 of the same paper.
\end{abstract}

\maketitle

\section{Introduction}

In \cite{AV24}, a \emph{flex} of a polyhedron $P$ is a continuous family $\{P_s\}_{s\in[\alpha,\beta)}$ with
$P_\alpha=P$, each $P_s$ combinatorially equivalent to $P$ with congruent corresponding faces and, for
$s>\alpha$, not congruent to $P$; a \emph{diagonal} is a segment joining two vertices that is not an edge
\cite[\S2]{AV24}. At the end of \cite{AV24}, Alexandrov and Volokitin pose:

\begin{quote}
``Problem 3. Is there a flexible polyhedron in $\R^3$, without boundary and without self-intersections, for
which all diagonals change during the flex?''
\end{quote}

We quote the English version on arXiv; in the journal version \cite{AV24} the problem has the same number,
and its Russian original asks explicitly that the lengths of all diagonals change. Alexandrov and Volokitin note that the Bricard octahedra have this property but have self-intersections, while the Steffen
polyhedron, a modification of it, and the $26$-vertex polyhedron of \cite{AV24} have no self-intersections
but each has a diagonal of constant length.

In 2024 Gallet, Grasegger, Legersk\'y and Schicho \cite{GGLS} constructed a flexible polyhedron $\Sub$
without self-intersections and with only $8$ vertices: a pentagonal bipyramid $\Pent$ with one face
subdivided into three \cite[Theorem~4.6]{GGLS}. We show:

\begin{theorem}\label{thm:main}
Along the flex of $\Sub$ given in the proof of \cite[Theorem~4.6]{GGLS}, each of the $10$ diagonals of $\Sub$ changes length:
its length is strictly monotone on a neighbourhood of the initial position. Hence $\Sub$, with the
restriction of that flex to a short interval, answers Problem~3 of \cite{AV24} in the affirmative.
\end{theorem}

\subsection*{Credits and what is new}
The polyhedron $\Sub$, its construction, the explicit parametrization of the flex, and the proof that
$\Sub$ is embedded and flexible are due to Gallet, Grasegger, Legersk\'y and Schicho \cite{GGLS,GGLSsupp};
Problem~3 is due to Alexandrov and Volokitin \cite{AV24}. We add only the observation that $\Sub$ answers
Problem~3 and an exact verification that all $10$ diagonals change. That the six diagonals of $\Sub$ which are
non-edges of $\Pent$ change is exactly the second half of the non-degeneracy condition of
\cite[Definition~2.7]{GGLS}; \cite{GGLS} does not state that this flex is non-degenerate. The four diagonals at
$\N$ lie outside that condition.

Atlason \cite{Atl} gives a second proof that the bipyramid $\Pent$ of \cite{GGLS} flexes, by cutting a Bricard octahedron of
the first type along a symmetric quadrilateral and twisting, and constructs a different embedded flexible
polyhedron with $8$ vertices and $12$ faces, with a larger range of motion. Other recent constructions of embedded
flexible polyhedra are in He and Guest \cite{HG} and Atlason and Guest \cite{AG}. We have not found Problem~3
of \cite{AV24}, or the question whether all diagonals change, discussed in \cite{GGLS,GGLSsupp}, in the later
paper \cite{AV25} of Alexandrov and Volokitin, or in \cite{Atl,AG,HG}; we have not searched the literature
beyond these. Alexandrov and Volokitin also cite an unpublished graduate thesis of Zaslavskij \cite{Zas} (Moscow
State University, 2019) whose title is \emph{Diagonals of flexible polyhedra}; according to \cite{AV24} it
constructs their $26$-vertex polyhedron in order to answer Problem~1. We have not been able to read it.
Alexandrov and Volokitin had it when they finished \cite{AV24}, and they still posed Problem~3 as open.

\subsection*{How this proof was found}
The observation, the computations and most of the text were produced by the AI system Claude
(Anthropic), working under the author's direction. No human mathematician has reviewed this paper.

\subsection*{Computations}
Numbers stated as exact are computed in rational arithmetic by two independent programs (one with SymPy,
one with exact dual numbers over Python fractions), which print the same values; the exact test for
self-intersections (Remark~\ref{rem:checks}) is in the first. A third program, written separately during an
AI review of the first version, recomputes them by another route (Remark~\ref{rem:checks}). Programs, outputs,
and a table that gives for each number of this paper the program and output that print it: \codeurl.

\section{The polyhedron}\label{sec:poly}

We recall the construction of \cite[Section~4]{GGLS}. For parameters $(t,a,x_3,y_3,z_3,\mu)\in\R^6$ put
$c=\frac{t^2-1}{t^2+1}$ and $s=\frac{2t}{t^2+1}$, let $\sigma_1(x,y,z)=(x,-y,-z)$ and
$\sigma_2(x,y,z)=(cx+sy,\,sx-cy,\,-z)$ (half-turns about the $x$-axis and about a line in the $xy$-plane), and set
\[
p_\T=(0,0,a),\quad p_\B=(0,0,-a),\quad p_3=(x_3,y_3,z_3),\quad p_1=\sigma_1(p_3),
\]
\[
p_5=\sigma_2(p_3),\qquad p_0=\mu p_1+(1-\mu)p_5,\qquad p_2=\sigma_1(p_0),\qquad p_4=\sigma_2(p_0).
\]
The bipyramid $\Pent$ has the ten faces $\{\T,i,i+1\}$, $\{\B,i,i+1\}$ ($i=1,\dots,5$, indices mod $5$).
The polyhedron $\Sub$ is obtained by removing the face $\{\B,1,2\}$ and adding a vertex $\N$ with the faces
$\{\N,\B,1\}$, $\{\N,1,2\}$, $\{\N,\B,2\}$, where \cite[Theorem~4.6]{GGLS}
\[
p_\N=p_1-\tfrac{9}{10}(p_2-p_1)+3(p_\B-p_1)+\tfrac35\,(p_2-p_1)\times(p_\B-p_1).
\]
$\Sub$ is a triangulated sphere with $8$ vertices, $18$ edges and $12$ faces. Its $28-18=10$ diagonals are
$\{1,3\}$, $\{1,4\}$, $\{2,4\}$, $\{2,5\}$, $\{3,5\}$, $\{\T,\B\}$, $\{\N,3\}$, $\{\N,4\}$, $\{\N,5\}$, $\{\N,\T\}$.
The initial realization of \cite[Lemma~4.5, Theorem~4.6]{GGLS} has parameters
\[
P_0=(t,a,x_3,y_3,z_3,\mu)=\bigl(-\tfrac58,\,1,\,\tfrac{15}{7},\,\tfrac{11}{4},\,\tfrac52,\,\tfrac27\bigr),
\]
which gives $p_\T=(0,0,1)$, $p_\B=(0,0,-1)$ and
\[
\begin{aligned}
p_1&=\bigl(\tfrac{15}{7},-\tfrac{11}{4},-\tfrac52\bigr), &
p_2&=\bigl(-\tfrac{7955}{4361},\tfrac{22691}{17444},\tfrac52\bigr),\\
p_3&=\bigl(\tfrac{15}{7},\tfrac{11}{4},\tfrac52\bigr), &
p_4&=\bigl(\tfrac{8585}{4361},\tfrac{18659}{17444},\tfrac52\bigr),\\
p_5&=\bigl(-\tfrac{2125}{623},-\tfrac{1797}{2492},-\tfrac52\bigr), &
p_\N&=\bigl(-\tfrac{231993}{43610},-\tfrac{87569}{87220},-\tfrac{117143}{30527}\bigr).
\end{aligned}
\]

\subsection*{The flex}
Let $F\colon\R^6\to\R^{15}$ send the parameters to the squared lengths of the $15$ edges of $\Pent$. In the
proof of \cite[Theorem~4.6]{GGLS} the authors give the flex as a curve
$a\mapsto p(a)=(t(a),a,x_3(a),y_3(a),z_3(a),\tfrac27)$ with $p(1)=P_0$ and $F(p(a))=F(P_0)$:
\[
t=-\frac{\sqrt{9529}\sqrt{A_2}}{76232\,a},\qquad
x_3=\frac{\sqrt{89}}{623}\sqrt{\frac{C_1-20\sqrt{A_1A_2}}{D}},\qquad
z_3=\frac{5}{2a},
\]
\[
y_3=\frac{\sqrt{89}}{2492\,a}\sqrt{\frac{320a^2\sqrt{A_1A_2}-C_2}{D}},
\]
where (we write $D$ for the polynomial called $B$ in \cite{GGLS})
\[
\begin{aligned}
A_1&=-2029832431225781\,a^4+3583108625879406\,a^2-1376807431326600,\\
A_2&=-69776\,a^4+744101\,a^2-436100,\qquad D=-3419024\,a^4+41949653\,a^2-21368900,\\
C_1&=14910363664\,a^6-192762292317\,a^4+1211236673778\,a^2-560045725400,\\
C_2&=4472093788624\,a^6-40400312279273\,a^4+38266083804200\,a^2-9318977290000.
\end{aligned}
\]
At $a=1$ every radicand is positive: $A_1A_2=6483769825^2$, $9529A_2=47645^2$,
$89(C_1-20\sqrt{A_1A_2})/D=1335^2$ and $89(320\sqrt{A_1A_2}-C_2)/D=6853^2$, which return exactly the values
of $P_0$. Hence $p$ is real-analytic on a neighbourhood of $a=1$. Along $p$ the triangle $p_\B p_1p_2$ keeps its
side lengths, so it is carried to its initial position by a direct isometry (a congruence of non-degenerate
triangles in $\R^3$ can always be taken direct); since the formula for $p_\N$ commutes with direct isometries,
the three edges at $\N$ keep their lengths too. Thus $p(a)$, $a$ near $1$, is a flex of $\Sub$ ($|p_\T p_\B|=2a$
is not constant).

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{lemma}\label{lem:rank}
The Jacobian matrix $DF(P_0)$, a $15\times6$ matrix of rationals, has rank $5$. Its kernel is spanned by
\[
v=(\dot t,\dot a,\dot x_3,\dot y_3,\dot z_3,\dot\mu)
=\Bigl(-\tfrac{91581}{95290},\ 1,\ \tfrac{1438349773}{1296753965},\ \tfrac{270965835}{259350793},\ -\tfrac52,\ 0\Bigr).
\]
\end{lemma}

\begin{proof}
Exact Gaussian elimination over $\mathbb{Q}$ (both programs).
\end{proof}

\begin{lemma}\label{lem:tangent}
$p'(1)=v$. Moreover, near $P_0$ the level set $\{F=F(P_0)\}$ is a smooth curve, and it coincides with the
image of $p$.
\end{lemma}

\begin{proof}
Differentiating $F(p(a))=F(P_0)$ at $a=1$ gives $DF(P_0)\,p'(1)=0$, so $p'(1)$ is a multiple of $v$ by
Lemma~\ref{lem:rank}; the $a$-component of $p'(1)$ is $1$, as is that of $v$. For the second statement,
choose $5$ of the $15$ components of $F$ whose gradients at $P_0$ are independent; by the implicit function
theorem their common level set through $P_0$ is, near $P_0$, a smooth curve $C$ with tangent $v$. The level
set of $F$ lies in $C$ and contains $p(a)$ for $a$ near $1$; since $p$ is injective (its $a$-coordinate is $a$)
with $p'(1)\neq0$, it covers a neighbourhood of $P_0$ in $C$.
\end{proof}

Only the first statement of Lemma~\ref{lem:tangent} is used in the proof of Theorem~\ref{thm:main}.
The derivatives below do not depend on how the flex of \cite{GGLS} is written: at $P_0$ the $18\times24$
rigidity matrix of $\Sub$ (one row for each edge, in the $24$ vertex coordinates) has rank $17$, so modulo the
$6$-dimensional space of trivial infinitesimal motions the infinitesimal flexes of $\Sub$ at $P_0$ form a space of
dimension exactly $1$, and the ratios of the derivatives in Table~\ref{tab:derivs} are determined by the coordinates
of $P_0$ alone (Remark~\ref{rem:checks}(d)).

\begin{proposition}\label{prop:derivs}
For each diagonal $\{u,w\}$ of $\Sub$, the derivative of $|p_u-p_w|^2$ in the direction $v$ at $P_0$ is the
nonzero rational number in Table~\ref{tab:derivs}.
\end{proposition}

\begin{proof}
Exact computation (both programs). The same computation gives derivative $0$ for all $18$ edges of $\Sub$.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrr}
\toprule
diagonal & $|p_u-p_w|^2$ at $P_0$ & derivative along $v$ & $\approx$\\
\midrule
$\{1,3\}$ & $221/4$ & $-7006291280/259350793$ & $-27.015$\\
$\{1,4\}$ & $33865525/854756$ & $-9137969008/259350793$ & $-35.234$\\
$\{2,4\}$ & $274587664/19018321$ & $983040/55447$ & $17.729$\\
$\{2,5\}$ & $2404370925/76073284$ & $-22551935334288/2054317631353$ & $-10.978$\\
$\{3,5\}$ & $1184325/17444$ & $2802516512/259350793$ & $10.806$\\
$\{\T,\B\}$ & $4$ & $8$ & $8.000$\\
$\{\N,3\}$ & $5122860000241/46594886450$ & $59266560692996/2328588722915$ & $25.452$\\
$\{\N,4\}$ & $4546800175201/46594886450$ & $242019022491710588/17615773688851975$ & $13.739$\\
$\{\N,5\}$ & $513670477307/93189772900$ & $5403207822694092/2516539098407425$ & $2.147$\\
$\{\N,\T\}$ & $19647187119893/372759091600$ & $198445122816/20771333975$ & $9.554$\\
\bottomrule
\end{tabular}
\caption{The ten diagonals of $\Sub$: squared length at $P_0$ and its derivative along $v$, that is,
$\frac{d}{da}|p_u(a)-p_w(a)|^2$ at $a=1$ (Lemma~\ref{lem:tangent}).}
\label{tab:derivs}
\end{table}

\begin{lemma}\label{lem:open}
Let $K$ be a finite $2$-dimensional simplicial complex in which every vertex and edge lies in a face. Among
realizations of $K$ in $\R^3$ with all faces non-degenerate, those without self-intersections form an open set.
\end{lemma}

\begin{proof}
Such a realization is injective if and only if, for every two distinct faces $\sigma,\tau$, the images meet
exactly in the image of $\sigma\cap\tau$. We show that each failure set is closed. If $\sigma\cap\tau=\emptyset$,
failure means that two compact triangles meet, a closed condition. If $\sigma\cap\tau=\{u,w\}$ with opposite
vertices $A$, $A'$, failure means that $A,A',u,w$ are coplanar with $A,A'$ strictly on the same side of the line
$uw$; a limit of such configurations with non-degenerate faces is of the same kind. If $\sigma\cap\tau=\{u\}$,
the two triangles meet only at $u$ if and only if the closed convex cones at $u$ spanned by their edges meet
only in $0$; failure means that the two cones contain a common unit vector, and by compactness of the sphere and
continuity of the (pointed) cones this is a closed condition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:tangent} and Proposition~\ref{prop:derivs}, for each diagonal $\{u,w\}$ the function
$a\mapsto|p_u(a)-p_w(a)|^2$ has nonzero derivative at $a=1$, hence is strictly monotone on an interval
$(1-\delta,1+\delta)$; with finitely many diagonals one $\delta>0$ serves for all of them. The realization at
$a=1$ has no self-intersections \cite[Theorem~4.6]{GGLS} (we also re-checked this exactly, Remark~\ref{rem:checks}),
so by Lemma~\ref{lem:open} and continuity of $p$ we may shrink $\delta$ so that $p(a)$ has no self-intersections
for $|a-1|<\delta$. Then $\{p(a)\}_{a\in[1,1+\delta)}$ is a flex of $\Sub$, a polyhedron without boundary and
without self-intersections, during which every diagonal changes length.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Problems~1 and~2]\label{rem:deg3}
In \cite{AV24}, Problem~1 asks for an embedded flexible polyhedron without boundary all of whose dihedral angles
change, and Problem~2 asks the same for a one-parametric one; Problem~1 is answered there. The authors remark
that a small diagonal $AB$ (with $A,B$ on two adjacent faces) is constant if and only if the dihedral angle at the
common edge is constant, and therefore call Problem~3 a generalization of Problem~1. This needs a small diagonal at every edge, i.e.\
the two vertices opposite an edge must not be adjacent. It fails for every edge at a vertex of degree~$3$, as for
the edges $\N\B$, $\N1$, $\N2$ of $\Sub$: the four vertices $\N,\B,1,2$ are pairwise joined by edges, so the two
vertices opposite each of these edges are adjacent, the tetrahedron spanned by $\N,\B,1,2$ is rigid, and the
dihedral angles of $\Sub$ at these three edges stay constant. Thus $\Sub$ answers Problem~3 but not Problems~1 or~2. Each of the other $15$ edges has a small diagonal
(all diagonals except $\{\N,4\}$ occur), so by Theorem~\ref{thm:main} its dihedral angle changes.
\end{remark}

\begin{remark}[Independent checks]\label{rem:checks}
(a) The two programs agree on every exact number in Lemma~\ref{lem:rank} and Table~\ref{tab:derivs}.
(b) With $p(a)$ evaluated in $60$-digit arithmetic, the $18$ squared edge lengths at $a=1.002$ and $a=1$ differ
by less than $10^{-59}$, and difference quotients of the squared diagonal lengths at $a=1$ agree with
Table~\ref{tab:derivs} to $15$ digits. (c) An exact test of all pairs of faces at $P_0$ (separating axes,
cone and side tests, in rational arithmetic) finds for $\Pent$ exactly the three intersecting pairs of
\cite[Lemma~4.5]{GGLS}, all involving $\{\B,1,2\}$, and for $\Sub$ none.
(d) The third program (standard library only, written without reading the first two) builds $p_2,p_4$ from the closed formulas
of \cite[Section~4]{GGLS} rather than from $\sigma_1,\sigma_2$, and obtains the infinitesimal flex from the kernel of
the rigidity matrix of $\Sub$ instead of the parameter Jacobian. At $P_0$ it finds rank $17$ and a $7$-dimensional
kernel, of which the trivial motions span $6$ dimensions; normalized by
$\frac{d}{da}|p_\T p_\B|^2=8$, its derivatives of the $10$ squared diagonal lengths are those of
Table~\ref{tab:derivs} and those of the $18$ edges are $0$. Its own exact intersection test agrees with (c), and a
short script of the same review gives again the rank and the kernel vector $v$ of Lemma~\ref{lem:rank}.
\end{remark}

\begin{remark}[How far the flex goes; numerical, not a proof]\label{rem:range}
Sampling $p(a)$ with $60$-digit arithmetic and bisecting, $\Sub$ stays free of self-intersections for
$a\in(0.94658,\,1.03197)$ on the branch through $a=1$, in line with the remark in \cite{GGLS} that the mobility
is very limited. The different $8$-vertex example of Atlason \cite{Atl} moves over a larger range; we have not
checked whether it also answers Problem~3. Between $a=0.9466$ and $a=1.0319$ the diagonals change visibly, for example
$|p_2p_4|$ from $3.651$ to $3.867$ and $|p_1p_4|$ from $6.427$ to $6.196$; the smallest change is that of
$|p_\N p_5|$, from $2.321$ to $2.356$.
\end{remark}

\subsection*{Acknowledgments}
This work was carried out with the AI system Claude (Anthropic), which produced the observation, the
computations and most of the text. The author takes full responsibility for the content. The polyhedron, its
flex and the parametrization used here are due to M.~Gallet, G.~Grasegger, J.~Legersk\'y and J.~Schicho
\cite{GGLS,GGLSsupp}; the question is due to V.~A.~Alexandrov and E.~P.~Volokitin \cite{AV24}.

\end{document}